\documentclass[a4paper,11pt]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\newtheorem{proposition}{Proposition}[section]

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\title{Noncommutative polynomial and moment models of quantum events:\\ algebraic representations, positivity, and algorithmic boundaries}
\author{Joaquim Reizi Higuchi\\\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{Version 0.6.1 (private review draft)}
\begin{document}
\maketitle
\begin{abstract}
Noncommutative moment methods connect positive functionals on free and presented *-algebras, finite-dimensional and infinite-dimensional GNS representations, semidefinite positivity certificates, and quantum event models. We survey the established free and tracial positivity theorems, matrix convexity, flat extensions, sparse optimization, quantum correlation hierarchies, and their effective limitations. Particular attention is paid to the distinction between finite scalar truncation, exact finite representation, and all-orders bounded representation. A rational five-projection relation obstruction, a fixed uniformly angle-separated partial lattice diagram, and a variable-source weak orthomodular poset obstruction explain distinct failures of finite exactness. For finite OMLs we give the known modular classification and its all-pair gap consequence; an explicit two-binary-context construction refutes a uniform word-degree test for complete positivity even with genuine all-order scalar compressions. We identify the separate assumptions in complete-order and sharp algebra gluing, and formulate residual quantitative research obligations without claiming solution of the general Hilbert representation problem.
\end{abstract}
\tableofcontents
\section{Scope and historical coordinates}
The broader quantum-logic context is described in Harding and Wang \cite{HW}. The moment method in quantum theory should be understood as a theory of representations of a specified algebra together with a positive functional, rather than as a universal replacement for quantum logic. In a commutative algebra the characters are ordinary point evaluations; for freely noncommuting variables the corresponding points are tuples of operators on carriers of arbitrary dimension. The passage from a signed functional to a positive Gram form, and then from that Gram form to actual multiplication operators, is the common method. What changes is the space of admissible functions, the positivity tests, the relations, and whether the representation is required to preserve a trace, an operator-system matrix order, or sharp projection meets.

The major developments divide into several intersecting histories. The free polynomial positivity theorem of Helton \cite{m60} identifies dimension-free matrix positivity with Hermitian squares, and its bounded constrained extension \cite{m39} uses quadratic modules. The subsequent exact convex version \cite{m41} provides finite-degree weighted certificates for monic linear pencils. Free rational functions introduce a different challenge, that a formal inverse need not exist at every point; \cite{m50,m89,m97} develops corresponding rational certificates. The tracial program \cite{m36,m65,m66,m67,m68,m69} substitutes cyclic equivalence for literal polynomial equality and has strictly different representation and positivity limits. The NPA hierarchy \cite{m92,m40}, constrained NPO \cite{m18}, and commuting-game approach \cite{m71} organize these techniques into systematically improvable bounds for probability and optimization. More recent sparse methods \cite{m17,m38}, invariant methods \cite{m74,m90}, and source-copy network hierarchies \cite{m77,m78,m79,m93} alter the amount of data in a relaxation, but not by silently changing the semantics of its limit. Each of these histories informs which kind of finite certificate is plausible.

\subsection{A comparison of six semantic classes}
\begin{center}\small
\begin{tabular}{p{.23\linewidth}p{.33\linewidth}p{.32\linewidth}}
Model & Positive datum & Information not automatically supplied\\\hline
Commutative polynomial algebra & measures on a specified scalar domain & atomic measure of uniform size\\
Free polynomial algebra & vector functional, Gram positivity & trace or finite-dimensional carrier satisfying all relations\\
Tracial algebra & cyclic positive functional & exact numerical matrix trace\\
Matrix-valued moments & block PSD, complete positivity & multiplicativity of a general map\\
Free spectrahedron & positivity at all matrix sizes & arbitrary nonconvex domain equality\\
Hilbert lattice & actual subspaces, meets and joins & uniform spectral gaps, finite algebraic moment certificates
\end{tabular}
\end{center}
For example, two projections can have the same state probabilities and different mutual angles; two states can share every tested scalar value on an operator system yet induce different values on products outside it. Thus equality of a finite data table is not a representation theorem. Throughout we indicate whether a result concerns exact existence, approximate realizability, uniform bounds, or a certificate of nonexistence.

\section{Axioms, presentations, quotients and positivity}
Let $\mathcal A=\C\langle x_1,\ldots,x_g\rangle$ with $x_i=x_i^*$ and involution given by conjugate-linear reversal of words. Matrix polynomials are elements of $M_d(\mathcal A)$, with transpose as well as involution on entries. Degrees are word lengths. For a two-sided *-ideal $I$ generated by a finite self-adjoint family of relations $R$, a unital representation of $\mathcal A/I$ is exactly a tuple satisfying $R$. This is the algebraic universal property. Operator norm bounds can be imposed by the relations or by inequalities $R_i^2-x_i^2\ge0$ and, if some bounded representation exists, one can take the supremum norm over all such representations and quotient the common kernel before completion. A polynomial identity of the resulting universal C*-algebra is not necessarily a formal ideal consequence in the original algebra: positivity and boundedness may force additional zero elements.

The Hermitian part is a real vector space. Write $\Sigma^2=\{\sum h_i^*h_i\}$. For a Hermitian inequality list $G$ the quadratic module $Q(G)$ in a quotient is generated by $\Sigma^2$ and $\sum f_i^* g_i f_i$, $g_i\in G$. A normalized positive functional nonnegative on this module represents the prescribed inequalities if left multiplication is bounded in its GNS space, as under explicit generator bounds or an Archimedean quadratic module. Without boundedness, the representation requires separate domain and growth analysis. It is not generally enough to require its value on each $g_i$ nonnegative. For example for $g=\mathrm{diag}(2,-1)$, the vector state at the first coordinate has $L(g)=2$, but choosing $f$ to send that vector to the second coordinate gives $L(f^*gf)=-1$. Localizers express precisely this distinction.

The same distinction controls the ideals appropriate to zero data. A hard identity $r(X)=0$ eliminates $u r v$ for all words $u,v$. A vector identity $r(X)\xi=0$ implies $a(X)r(X)\xi=0$ for every $a$, and describes a left ideal, but need not imply $r(X)=0$ on the entire carrier. The left Nullstellensatz \cite{m57} characterizes real finitely generated left ideals in the free *-algebra by their finite-dimensional point-vector vanishing radical; the real-radical algorithm repeatedly adds forced elements from sums of squares. A finite-codimension real two-sided *-ideal is instead the kernel of one finite matrix representation by the theorem in \cite{m58}; infinite codimension cannot simply be dropped. The rationally resolvable ideal results \cite{m16} give a further exact class through specific substitution properties. The commutative-coefficient free-module theorem \cite{m59} is a useful comparison, not a substitute for a free algebra result. These boundaries point to the correct notion of quotient before attempting an effective algorithm.

\subsection{The tracial quotient is not an algebra quotient}
For trace moments, $L(ab)=L(ba)$. In particular $L$ annihilates the linear space $[\mathcal A,\mathcal A]$ spanned by commutators. The quotient by this space is a vector space of cyclic words: it is not generally an associative algebra. Multiplying an element known to be a commutator by an arbitrary word can destroy cyclic vanishing. In $M_2$, for instance $[e_{12},e_{21}]=e_{11}-e_{22}$ has trace zero, whereas multiplication by $e_{11}$ gives trace one (with unnormalized trace). Consequently the tracial Nullstellensatz \cite{m37} and trace-SOS methods require genuinely cyclic, rather than two-sided algebraic, reasoning. Tracial algebraic vanishing over generic matrices over an algebraically closed field is not tracial positivity under operator *-constraints.

An important finite-dimensional distinction follows from the representation of a tracial state on $\bigoplus_j M_{d_j}(\C)$. It has the form $\sum_j \lambda_j\operatorname{tr}_{d_j}$ with $\lambda_j\ge0$, $\sum\lambda_j=1$. This is a finite-dimensional tracial model even for irrational $\lambda_j$. A single normalized trace of an embedding into $M_D$, however, has $\lambda_j=d_jm_j/D$ with integer multiplicities $m_j$. Equality of these notions would erase the irrational-rank obstruction described below. A general finite-dimensional vector state is an arbitrary density matrix state, and is not required to be tracial.

\section{Substructures, generated algebras and composition}
If $B\subseteq A$ is a unital *-subalgebra, a positive state restricts to $B$; its cyclic GNS representation after restriction is obtained on the closure of $B\xi$. Thus restriction may lose an entire reducing summand. If the state is faithful on $A$ then its restriction to $B$ is faithful. In the other direction a state on a C*-subalgebra extends to a state on the ambient C*-algebra by norm-preserving positive extension, but prescribed extensions on several subalgebras need not agree. When a compatible family is given on a finite tree of inclusions, one must distinguish extension to a universal free amalgam from faithful realization in a finite matrix algebra (see Section~\ref{sec:tree}).

Free products, graph products, minimal and maximal tensor products describe different combinations of relations. A free product retains no commutation between different source algebras unless imposed. A graph product imposes commutation only on designated edges. The full graph product may have tracial stability in the special situations of \cite{m14}; this is approximate-relation repair in tracial norm, not a theorem on arbitrary glued diagrams. The minimal tensor product represents spatial joint operators; the maximal tensor product admits commuting representations on a common carrier. This distinction is indispensable in entangled games. The equivalence investigated in \cite{m34} relates tensor norm equality for full free group C*-algebras to correlation comparisons, and the refutation of Connes embedding through \cite{m13} prevents using the conditional equality as a theorem. Separate the unrestricted finite models, their closure, and commuting models.

Products supply simple structural examples. Direct sums of representations preserve polynomial identities and positive semidefiniteness. If $\pi_1,\pi_2$ are pointed models and $t\in[0,1]$, their direct sum with distinguished vector $(\sqrt t\,\xi_1,\sqrt{1-t}\,\xi_2)$ gives the convex combination of their moment functionals. Thus projections of an unconstrained state space onto finitely many moment coordinates are convex, even when the carrier class includes arbitrary finite dimensions. If the carrier dimension is fixed this argument need not preserve it. The distinction is especially relevant to dimension witnesses \cite{m72,m100}.

\section{Representation by GNS: the compactness proof}
\label{sec:compactness}
For a finite list of projection symbols, assume the hard relation family $R$ is finite and closed under adjoint as a generating family. Fix finitely many Hermitian inequalities $g_j(X)\succeq0$ of specified degrees, and finitely many scalar inequalities in given moments. For each integer order $r$ a candidate $L_r$ is a complex linear, *-preserving normalized functional on words of length at most $2r$. Its moment matrix is positive semidefinite; it kills $u r_\ell v$ whenever $|u|+\deg(r_\ell)+|v|\le2r$; it satisfies every localizer $L_r(f^*g_j f)\ge0$ whenever $2\deg f+\deg g_j\le2r$. Polarization gives the corresponding multiword localizer entries. For scalar inequalities we require continuous functions of the designated finite moments, with closed comparison signs, and only impose them once the degree allows evaluation.

\begin{proposition}[All-orders compactness for projections]
There exist such functionals for every sufficiently large order if and only if there is a Hilbert-space representation by projections with a unit vector satisfying every prescribed relation, operator inequality, and scalar moment constraint. Consistency of the given truncated functionals is not an extra assumption.
\end{proposition}
\begin{proof}
Forward direction: let $w=x_i v$ have length at most $r$. Since $x_i^2=x_i$ is among the relations, at this order
\[
 L_r(w^*w)+L_r(((1-x_i)v)^*(1-x_i)v)=L_r(v^*v).
\]
Both terms are nonnegative by Gram positivity. Induction starting from $L_r(1)=1$ gives $L_r(w^*w)\le1$. For any word of length at most $2r$, write it as $u^*v$ with $|u|,|v|\le r$, and use Gram Cauchy--Schwarz to obtain $|L_r(u^*v)|\le1$. A diagonal subsequence on the countably many words, with orders tending to infinity, defines $L(w)$ for every word. Extend linearly; it remains normalized, *-preserving, positive on squares and on each localizer, and annihilates every two-sided ideal multiple because any single finite test is eventually present. Scalar constraints pass to the limit by continuity and closedness.

Let $N=\{a:L(a^*a)=0\}$. By Cauchy--Schwarz this is the radical of the Gram form. For a projection generator, the same calculation gives $\|x_i a\|_L\le\|a\|_L$ on all finite polynomials. Hence $N$ is invariant under left multiplication by all generators and is a left ideal. Left multiplication defines bounded self-adjoint contractions $\pi(x_i)$ on the completion of $\mathcal A/N$. The relation annihilation implies $\pi(r_\ell)[a]=[r_\ell a]=0$, since the squared norm of this vector expands into ideal multiples. Each generator is therefore a projection. The vector $\xi=[1]$ has norm one, and $L(a)=\langle\xi,\pi(a)\xi\rangle$ in the convention linear in the second variable. For every polynomial $a$, localizer positivity gives $\langle[a],g_j(\pi)[a]\rangle\ge0$. Density of such vectors and bounded self-adjointness imply full operator positivity. The scalar tests hold by construction. The reverse direction is truncation of the vector functional.
\end{proof}

The proof extends to self-adjoint bounded generators with explicit ball localizers, by induction using $L_r(v^*x_i^2v)\le R_i^2 L_r(v^*v)$ and the corresponding word-dependent bounds. For general Archimedean modules the norm certificate can have degree larger than two and a finite initial degree buffer must be included. This is the mechanism underlying \cite[Theorem 1]{m18} and the projection-state hierarchies \cite{m15,m40}. It is not a guarantee of an effective convergence rate, a dimension bound, or a finite flat extension. In the unbounded setting the extra growth and domain issues of affiliated operators in \cite{m45} require a separately formulated moment problem. In their Theorem 7.1, a normalized real symmetric functional satisfying $\phi(aa^*)=\phi(a^*a)\ge0$ for all free polynomials and a growth bound $\phi(x_j^{2r})\le (2r)!M^r$ for every $r,j$ has a tracial affiliated-operator representation with all moments finite. The positivity and trace hypotheses are essential; factorial growth alone is not a realization test.

\subsection{Flatness and classification of finite moment representations}
Suppose a full positive functional has finite-rank moment matrix. Its Gram quotient is finite-dimensional, and left multiplication (when bounded) gives a finite-dimensional realization. For a finite truncated row list, rank is instead just a dimension of a vector space of word vectors. Rank stabilization alone is useful only if the multiplication of these vectors by the generators is well-defined and satisfies the relations. A flat extension theorem supplies exactly this missing condition under the hypotheses on the border and relation degrees.

The simplest reconstruction calculation is for an unconstrained self-adjoint free tuple. If $M_r$ is positive and $\operatorname{rank} M_r=\operatorname{rank} M_{r-1}$, its Gram space is spanned by vectors $v_w$ with $|w|\le r-1$. Define $X_i v_w=v_{x_iw}$ for those words. For any relation $\sum c_wv_w=0$, the proposed image is orthogonal to every $v_z$ with $|z|\le r-1$, because $\langle v_z,v_{x_iw}\rangle=\langle v_{x_iz},v_w\rangle$. These $v_z$ span, hence the image vanishes and $X_i$ is well-defined. This identity also makes $X_i$ self-adjoint. Induction realizes every word vector of length at most $r$, so splitting any word of length at most $2r$ into $u^*v$ gives exactly its extracted moment. To impose polynomial constraints or hard relation identities on all of the space, we still need their tests against a spanning family: for instance $L(a^*rb)=0$ for $a,b$ of degree at most $r-1$ is too high in degree when $\deg r>2$, so the basic consecutive-rank test as stated must not be applied indiscriminately to a constrained quotient.

The rank criteria \cite[Theorem 2]{m18}, the algebraic border criteria of \cite{m42}, and the tracial extension of \cite{m36} address different versions of this well-definedness issue. In the tracial case the full representation can be decomposed into matrix blocks with a convex combination of normalized traces. Large but finite rank is not itself a failure; the numerical problem is that deciding exact rank from floating-point eigenvalues near zero is unstable. In \cite{m52}, robust extraction estimates depend on the smallest positive eigenvalue of a fixed Gram matrix; consequently theorems with such constants do not justify a universal cutoff from a small numerical eigenvalue alone. Path *-algebras \cite{m81} have their own flat extension via Gröbner reduction. The commutative sparse border result \cite{m44} uses a monomial basis connected to the unit, and counterexamples show that arbitrary indexing cannot replace the hypothesis.

\section{Free positivity, spectrahedra and certificates}
The central duality has two objects: the moment cone of positive linear maps, and the SOS cone of polynomials nonnegative on every representation in the model class. If $w_d$ is an ordered column of all words of degree at most $d$, a Hermitian square certificate of degree at most $2d$ can be written $w_d^*Qw_d$ with $Q\succeq0$; a factorization $Q=V^*V$ gives the squares. Coefficient matching is linear because multiplication of words is formal. Adding $f^*g_jf$ terms corresponds to adding one Gram block for each constraint, with degree adjusted to $2d-\deg(g_j)$. The SDP primal minimizes $L(f)$ over normalized feasible moments; the dual seeks the largest $\lambda$ such that $f-\lambda$ belongs to the truncated quadratic module. Weak duality follows just by evaluating a candidate certificate at a candidate functional; strong duality and attainment require hypotheses beyond this formal relationship.

Helton's theorem \cite{m60} supplies a sharp contrast with classical real algebraic geometry: in the free polynomial setting positivity at all finite matrix sizes implies a sum of Hermitian squares. Dimension-free operator positivity is much stronger than pointwise scalar positivity. For constrained positivity Helton and McCullough \cite{m39} establish a strict positivity certificate under boundedness conditions. The free convex result \cite{m41} improves this to nonstrict positivity with degree control for a monic linear pencil. A useful special family consists of the free ball and polydisc, where \cite{m53} obtains exact finite SDP eigenvalue optimization with explicit degree. One cannot infer that every nonlinear presentation has this property. In particular, a word equality is an operator identity, not a convex positivity domain, and proving it using the dual cone entails the correct quotient.

Consider a monic Hermitian pencil $L=I+\sum A_i x_i$. It is compatible with direct sums and isometric compressions: $L(V^*XV)=(I\otimes V)^*L(X)(I\otimes V)$. These operations define matrix convexity. The representation result \cite{m94} converts a bounded convex graded invertibility component of a free polynomial with invertible constant into an LMI domain. The minimal realization treatment \cite{m47} makes connections with irreducible polynomial factors and the structure of the pencil. These theorems concern convexity at \emph{every} matricial level, not mere scalar convexity. A polynomial positive only on a scalar convex interval may have arbitrary nonlinear behavior at larger matrix dimensions.

For two pencils the inclusion of bounded free spectrahedra is tested by a CP map between the finite-dimensional coefficient operator systems, in the form of a dilation of the target pencil from the source; see \cite{m70,m33}. The Choi matrix supplies an SDP for the map, and Stinespring dilation gives the certificate. Operator coefficients and unbounded scalar-level sets require the enlarged coefficient system treated in \cite{m32}. A version of the implication can be seen directly: if $\Phi$ is UCP and $\Phi(A_i)=B_i$ then
\[
 I+\sum B_i\otimes X_i=(\Phi\otimes\mathrm{id})(I+\sum A_i\otimes X_i)\succeq0
\]
whenever the right input is positive. The reverse implication needs all-level tests and the particular pencil hypotheses, not a scalar separation argument.

There is a second use of matrix-valued moments, in convex hulls of nonconvex polynomial domains. The matrix convex hull is formed by compressions of direct sums of finite evaluated tuples. The operator convex hull allows compressions of possibly infinite-dimensional tuples. In \cite{m95}, finite-rank moment sequences characterize the former and Archimedean infinite sequences describe the latter. This distinction recurs in operator-system matrix ranges and should not be confused with the scalar convex hull of feasible numerical data. Equality of the two hulls at a finite level needs a separate argument.

\subsection{Rational expressions and domains}
Noncommutative rational expressions are built from polynomials using sums, products, and inverse operations wherever defined. Two expressions can represent the same free skew-field element but have different formal evaluation domains. A proof of positivity of the rational function therefore must say which representatives/domains it concerns. For regular expressions defined everywhere on a monic free spectrahedron, Pascoe \cite{m97} introduces an additional variable for each inverse subexpression with the corresponding two-sided inverse identities, applies a polynomial positivity theorem, and substitutes back. The resulting rational weighted squares are defined on the original domain. The positive regular rational function realization method \cite{m50} supplies an alternative algebraic format and finite SDP on a prescribed realization span.

Volčič \cite[Theorem B]{m89} proves a rational Positivstellensatz permitting singularities of the function on a free spectrahedron, with positivity on its actual domain and certificate in the free skew field. The proof uses finite-dimensional rational spans, separation, a rational GNS step, and a block extension of a matrix pencil to retain invertibility. This is not achieved by simply replacing each inverse by a new arbitrary variable: the extension step controls the domains. For symmetric minimal descriptors, \cite{m96} separately characterizes hidden singularities and extends free LMI representation to bounded convex rational positivity domains. Recent operator-coefficient work \cite{m51} uses UCP pencil terms where finite-dimensional coefficient assumptions do not apply. All these results are statements about matrix/operator positivity rather than tracial cyclic positivity.

Symmetry may reduce the coefficient ring as well as the Gram representation. The finite solvable-group invariant skew-field theorem and transformed rational pencil of \cite{m90} explain why exact invariant certificates can sometimes be expressed entirely in invariants. This is distinct from averaging Gram variables in \cite{m74}, which reduces an SDP when the objective and constraints themselves are invariant; it does not prove finite-degree exactness. This distinction is important in permutation-invariant multiparty models.

\section{Tracial moment theory and positivity without matrix realization}
Cyclic positivity is weaker than operator positivity. A matrix $f(X)$ with negative eigenvalues may have positive trace. For a fixed free polynomial $f=f^*$ a sum of Hermitian squares modulo commutators implies nonnegative trace, but the converse is false. The tracial moment theorem of Burgdorf--Klep \cite{m36} uses positivity, Hankel structure, cyclicity and finite rank to obtain exact finite-dimensional tracial representations, and establishes flat extension under the stated rank condition. Their quartic theorem \cite{m65} gives a useful positive low-degree result: the symmetric bivariate quartic case is governed by cyclic SOS. The results on singular quartic matrices \cite{m61} and quadratic varieties \cite{m62} expose constraints invisible to raw PSD rank and give specified classification cases. These results are not the general multivariate tracial moment problem. They show why rank-to-variety information should be used before attempting a blanket degree estimate.

For fixed matrix size, polynomial identities and trace identities enter the representation. The generic matrix positivity results \cite{m69} provide fixed-size Positivstellens\"atze, using identity ideals and Archimedean bounds. The algebraic trace extension result of Netzer--Thom \cite{m23} explains that generic matrix algebras over commutative coefficient fields behave differently from ordinary complex numerical matrices. Approximation by positive traces satisfying prescribed low-degree identity ideals does not imply microstate approximation by actual finite-dimensional normalized matrix traces. In the univariate trace-polynomial analysis \cite{m46} moment/Hankel constraints already provide examples where rational normalized ranks cannot exactly realize irrational values despite arbitrarily close approximation. The fully multivariate theory \cite{m55} addresses trace polynomial positivity over tracial von Neumann algebras under an Archimedean module; extension to nonlinear state-polynomial objectives has the distinct nontracial framework \cite{m43}.

\subsection{A rational relation obstruction to exact finite matrix trace}
The following consequence of the five-projection sum theorem is useful because it uses rational input and does not rely on irrational coefficients in the relations. Let $P_1,\ldots,P_5$ be projections, set $S=\sum P_i$, and impose
\[
 [S,P_i]=0\quad(1\le i\le5),\qquad 2S^2-10S+11I=0.
\]
All relations can be enforced by the rational tracial equations $\tau(r^*r)=0$ for the displayed polynomials $r$, using a faithful trace in an actual tracial algebra. The two spectral roots are $(5\pm\sqrt3)/2$, both irrational. By the appendix theorem of Ozawa in \cite{m25}, the hyperfinite $\mathrm{II}_1$ factor admits five projections whose sum is the smaller root times $I$; this value lies strictly between $(5-\sqrt5)/2$ and $(5+\sqrt5)/2$ and satisfies the stated interval hypothesis of that theorem.

In a finite nonzero matrix model, each eigenspace $E$ of $S$ is reducing for every $P_i$ by the commutators. On a nonzero such eigenspace the normalized trace of the sum is
\[
 \lambda=\frac{\sum_i\operatorname{rank}(P_i|_E)}{\dim E}\in\mathbb Q,
\]
contradicting the polynomial equation. There is thus no nonzero finite matrix realization even though the input is rational and an actual tracial representation exists. This is an elementary consequence of known results, not a new undecidability theorem. It is stronger than merely failing to approximate a fixed irrational scalar by rational traces exactly, because the relation itself is rational. It also rules out a uniform finite-dimensional bound for general finite projection-presentation moment lifting, before imposing a lattice structure. The five-projection nonclosure results \cite{m25,m26} concern the related distinction between exact finite and limiting correlations. Recent synchronous-model separations \cite{m27} concern specifically binary models and should not be generalized to all trace constraints without an additional reduction.

\subsection{Approximate trace, trace stability and the Connes boundary}
An approximate microstate in a tracial algebra preserves finitely many traces to a desired tolerance, while an exact finite representation preserves all algebra relations as operators and is stronger. Tracial stability \cite{m2} concerns when approximate representations may be repaired in the specified tracial metrics; the hypotheses of its equivalence cannot simply be replaced by residual finite-dimensionality. The ultraproduct lifting and self-stability results \cite{m21,m22} formulate approximation in the ultrapower setting. Quasidiagonal trace theorems \cite{m5,m6,m12} under nuclearity/exactness and UCT hypotheses yield highly structured asymptotically multiplicative completely positive maps, not arbitrary exact finite-dimensional *-representations. The quantum-group embedding class \cite{m24} illustrates that special positive approximation theorems remain relevant after general Connes embedding is refuted.

The historical cyclic SOS reformulation \cite{m66}, with its indispensable real-case correction \cite{m67}, equated Connes embedding with a positivity assertion using a perturbed cyclic quadratic module for contractions. Since the embedding conjecture is false by \cite{m13}, the equivalence cannot be read as a universal trace certificate. It implies the existence of matrix-trace-positive tests outside the relevant perturbed cone. The correction to a flawed proposition in the original paper is important in real models; one must not re-use the original uncorrected argument. The continuous universal theory of $R$ is noncomputable \cite{m11}, hence there is no computable uniform matrix-size approximation bound of the specified type. This is different from decidability of an exact algebraic equality in matrices of one given size. The historical conditional computability approach \cite{m20} predates the negative answer and must be read with its hypotheses.

\subsection{An instructive solved trace inequality and an unsolved general theory}
The Bessis--Moussa--Villani conjecture linked positivity of the Laplace transform of $\operatorname{Tr}e^{A-tB}$ ($A=A^*$, $B\succeq0$) to nonnegative traced coefficients of matrix powers for positive semidefinite inputs \cite{m86}. The variables need not commute; writing a coefficient as a sum of words does not make each word positive. The cyclic SOS program produced substantial special coefficients \cite{m83}, effective reduced Gram supports \cite{m84}, and rigorous obstructions to the cyclic SOS/descent approach \cite{m91}. The analytic proof by Stahl \cite{m85} nevertheless established the original conjecture by studying the spectral branches and resulting positive measure. Hansen's special functional class \cite{m87} illustrates integral representations providing positivity for operator-monotone decreasing functions. The episode proves the danger of identifying failure of one certificate with falsity of the intended trace inequality. Even the exact univariate trace-convex derivative criterion \cite{m88} exploits a particular one-variable structure; it cannot be extrapolated to arbitrary trace-positive polynomials.

\section{Worked comparisons: scalar data, positivity, and representation}
For one projection $p$ every polynomial reduces to $1$ or $p$. A normalized Hermitian functional with $a=L(p)$ has moment matrix
\[
 M_1=\begin{pmatrix}1&a\\a&a\end{pmatrix}.
\]
Positivity is equivalent to $0\le a\le1$. Each admissible value is realized by the vector $(\sqrt a,\sqrt{1-a})$ on $\C^2$, with $p$ the first coordinate projection. If $a=0$ or $1$ the cyclic model collapses one spectral value, although the abstract universal algebra has two. Thus feasibility of a state does not imply faithful realization by its cyclic representation.

For two commuting projections $p,q$, write $a=L(p),b=L(q),c=L(pq)$. Their four joint atoms $pq,p(1-q),(1-p)q,(1-p)(1-q)$ generate a Boolean algebra. Positivity is equivalent to
\[
 c\ge0,\quad a-c\ge0,\quad b-c\ge0,\quad 1-a-b+c\ge0.
\]
Any such triple is realized by a vector in $\C^4$ with those four squared coordinates and diagonal projections. This is no longer a valid complete description for noncommuting projections: $p(1-q)$ may not even be selfadjoint. For $m$ mutually commuting projections, each sign pattern produces an orthogonal joint atom, possibly zero, by multiplying $p_i$ or $1-p_i$. The sum is one. Imposing further polynomial equalities simply removes all atoms on which the relation fails. Every positive functional is a probability distribution on the surviving atoms and therefore has a representation on at most $2^m$ atoms. Faithfulness of the quotient can be obtained by using every surviving atom. This is an effective finite class; enumerating Boolean tuples is not an algorithm for noncommuting models.

\subsection{Angle profiles and norm endpoints}
Let $p=e_{11}$ in $\C^2$ and $q=|v\rangle\langle v|$ for $v=(\cos\theta,\sin\theta)$, $0<\theta<\pi/2$. For normalized trace,
\[
 \tau(p)=\tau(q)=1/2,\quad
 \tau(pq)=\tfrac12\cos^2\theta,\quad
 \|p-q\|=\sin\theta,\quad \|pqp\|=\cos^2\theta .
\]
The lattice generated by the two lines and their complements has the same six-element structure for all these angles. In one fiber the trace pair-product determines the angle; in a direct sum the average is not the maximum. Two equally weighted fibers with squared cosines $1/4,3/4$ and two with both squared cosines $1/2$ have identical normalized traces through degree two, but distinct norm endpoints $3/4$ and $1/2$ for $pqp$.

For any $d\ge1$ choose $d+2$ distinct parameters inside $(0,1)$. The associated $(d+1)\times(d+2)$ Vandermonde matrix for powers zero through $d$ has a nonzero null vector, all entries nonzero by invertibility of each $(d+1)$-column square submatrix. Split its positive and negative parts into two probability distributions by normalizing with their common positive sum. They have disjoint supports, identical moments through $d$, and different maximal parameters. Use the weights on corresponding two-dimensional fibers to produce finite-dimensional tracial states. An alternating word of projections reduces using $pqp=\cos^2\theta\,p$, $qpq=\cos^2\theta\,q$, so its trace is polynomial in this parameter. Any chosen finite word cutoff is reproduced by taking $d$ at least that cutoff. Yet the norms of $pqp$ differ. Here arbitrary tracial weights on a direct sum are allowed; exact realization by a single normalized matrix trace would require rational weights. This elementary calculation concerns finitely many scalar moment data; it neither disproves finite norm attainment nor all-order determination of the compactly supported parameter measure.

\subsection{Order reflection versus pair separation}
For genuine projections $P,Q$, $P\le Q$ if and only if $(I-Q)P=0$. Nonorder has a positive witness
\[
 L(P(I-Q)P)=L(((I-Q)P)^*((I-Q)P))>0.
\]
Equality failure is detected instead by $L((P-Q)^2)>0$, which does not imply nonorder in either particular direction. Given finitely many designated nonorders and unequal pairs realized in one model, choose one detecting vector for every nonzero positive witness and average the finitely many states. This supplies a common positive margin for that fixed list. Compactness applies if these scalar constraints are explicitly included. It is not valid to substitute pair separation for directed order reflection.

For instance a line and its containing plane are distinct, with squared-difference expectation one on a unit vector perpendicular to the line in that plane. Nevertheless they are comparable. If an input poset declares them incomparable, their representation fails order reflection despite successful pair separation. Conversely for a lattice with all exact meets preserved and injective labels, order reflection follows from $a\wedge b=a$. A strong representation criterion thus must preserve the designated operations, not merely the distances between images.

\subsection{Exact certificates and numerical near-flatness}
With algebraic input moment values one can construct a word basis using exact kernel calculations, form multiplication matrices, check every hard relation by matrix arithmetic, and verify PSD by exact congruences or principal minors. A numerical near-flat solution supplies none of these equalities automatically. Treating a small eigenvalue as zero can eliminate a required nonzero difference, change an ideal, or destroy exact feasibility. The robust extraction theorem \cite{m52} quantifies sensitivity under its conditioning hypotheses; its estimates are not a general conversion of floating-point tolerance into mathematical equality.

An effective finite certificate should supply a retained word basis, exact multiplication matrices, exact PSD Gram data or a certified factorization, full checks of polynomial identities and operator localizers, and actual comparison witnesses. For sparse models add the full edge algebra and exact overlap identification. If one of these is absent, the result may certify feasible moment data but not a representation of the entire presentation. A dual certificate consists of a finite exact SOS/localizer/ideal expression proving contradiction with the required normalized state; verify every coefficient identity and Gram block. Primal and dual numerical evidence can guide the construction but do not replace this verification.

\section{Comparative research frontier}
A uniform bound over a varying family differs from termination for every fixed source. An all-order representation on an infinite carrier differs from exact finite realization of those same relations. A local reconstruction with faithful overlap identifications differs from reconstruction of overlap identifications from scalar data. These distinctions determine whether a proposed theorem has actually answered its original question.

For given local finite matrices the problem of unitary transport on a fixed finite carrier can be formulated as real polynomial feasibility with real and imaginary parts of the unitaries. If the dimension is not fixed, the same formula becomes an unbounded family of problems. Running intersection describes how variables occur, not whether local edge algebras can be faithfully identified after moment extraction. A valuable residual is a dimension bound for joint faithful models in a genuinely specified local-algebra class, or a counterexample within that class whose local charts and all specified interfaces actually satisfy the hypotheses. The rational five-projection trace obstruction does not automatically have the required sparse-tree shape; its incidence cover and mixed relations would have to be checked. The fixed-source angle-localized relation diagram below is not a weak-OMP-only obstruction. These restrictions matter.

When full finite-dimensional local algebras and compatible faithful traces are supplied, tree existence is already settled by the theorem below. The residual question is quantitative or concerns recovery of the data from weaker input. A useful classification scheme records whether algebras are supplied or reconstructed, whether overlap data are complete operator words or scalar marginals, whether images must be sharp, what relations span the cover, and which norm or probability margins must survive. The prior results on free convex positivity, tracial stability, sharp complete-order rigidity, and sparse flat reconstruction supply different mechanisms. The next theorem should combine these mechanisms only with their actual assumptions, not substitute one kind of positivity for another.

\section{States}
A normalized positive functional on a unital C*-algebra is a state. A faithful state separates every nonzero positive element, whereas a cyclic state in a faithful representation need not itself be faithful. In a separable C*-algebra one obtains a faithful state by choosing countably many positive norm-detecting states and a summable convex combination; this is useful to test positivity without invoking a fictitious trace. In the finite marked-diagram setting a finite average of distinguishing vector states suffices for the finitely many nonzero differences, yielding one positive minimum margin. The margin depends on the model and is not uniform over arbitrary presentations.

The state polynomial approach \cite{m43} allows objectives nonlinear in state values, e.g. a covariance
\[
 L(XY+YX)/2-L(X)L(Y).
\]
Products of state values are scalars, not the state value of an operator product. A rational state-polynomial positivity certificate may use the positivity of minors of the scalar moment matrix. It neither identifies all those objective expressions with ordinary polynomial operator inequalities nor provides a normalized trace in the GNS carrier. In the trace polynomial setting the relevant invariance under cyclic permutations and the range of tracial models must be tracked separately \cite{m55}.

\section{Probability}
For a PVM $\{P_a\}$, the map $a\mapsto L(P_a)$ is nonnegative and normalized. Compatible contexts must respect shared outcome labels. A finite contextuality hypergraph with one projection per event and one partition-of-unity equation for each edge has a simple universal algebraic presentation. The hierarchy in \cite{m15} identifies its all-order probabilities with projection-state probabilities on a possibly infinite Hilbert carrier. Graph-only exclusivity conditions give a different relaxation, exemplified by the graph-theoretic quantum correlation work \cite{m28}: Lovasz-type bounds retain adjacency constraints, whereas specified measurement scenarios additionally impose normalization, consistency and factorization conditions.

For two dichotomic measurements with trivial dynamics, the two-projection structure permits a much sharper description. As analyzed in \cite{m63}, the continuous two-by-two matrix fibers and their central mixing parameter lead to moment recurrences of Bernstein type together with Bloch-disc inequalities. Discretizing the central parameter and taking limits gives the stated complete criterion. The restriction to two measurements is essential; no similar one-parameter spectrum for arbitrary tuples is available.

A single vector state gives sequential projective-measurement probabilities of the form
\[
 \|P_{a_k}\cdots P_{a_1}\xi\|^2
 =L(P_{a_1}\cdots P_{a_k}P_{a_k}\cdots P_{a_1}).
\]
For an unconstrained finite sequence of projective measurements the exact finite-history Gram test of \cite{m76} uses projections onto subspaces spanned by word vectors with a prescribed first letter. Spatial commutation and independent source states constitute further restrictions not encoded by finite temporal probability data. In particular a finite probability table alone does not recover the lattice or C*-algebra.

\section{Measurement, complete positivity and finite histories}
Effects satisfy $0\le E\le I$ rather than $E^2=E$. Each POVM has a projective dilation but simultaneous structured dilations are not automatic: the quantum magic square obstruction \cite{m35} shows that independently valid row and column POVMs need not admit one common quantum permutation dilation. The dilation property asks for compatible projections on an enlarged space, with preservation under compression, not equality of arbitrary moment sequences. A matrix-valued moment functional $F$ is naturally a compression $V^*\pi(\cdot)V$ when it extends as a UCP map. For words $w_1,\ldots,w_s$ and vectors $a_i$, the block positivity inequality
\[
 \sum_{i,j}\langle a_i,F(w_i^*w_j)a_j\rangle
 =\left\|\sum_i\pi(w_i)Va_i\right\|^2\ge0
\]
expresses the additional information. Scalar positivity of each diagonal entry is insufficient, as the transpose example below demonstrates.

Named sharp data behave differently from unsharp effects under completely positive maps: if a UCP map sends a projection to a projection, equality in the Schwarz inequality places it in the multiplicative domain. Thus exact sharp prescriptions can force a *-representation on the generated algebra. A scalar history that features finitely many words cannot enforce all such equalities at the operator level. Projection profile blindness and separator transport in the author's private studies below support this warning in precise classes; they do not identify an arbitrary matrix-order obstruction with a scalar moment obstruction. Assemblage moment matrices \cite{m80} organize subnormalized conditional states and give quantitative steering and incompatibility bounds, with specified no-signalling and PSD conditions. These are different observables from a projection-lattice incidence table or a full process tomography map.

\section{Composite systems and sparse gluing}
The tensor product of independent finite systems combines product states by $L_{12}(a\otimes b)=L_1(a)L_2(b)$. An arbitrary joint state can be entangled. To impose independence of sources in a network requires additional factorization conditions, often polynomial in probability data; neither commutation of observables nor agreement on shared edge words entails this independence. Quantum inflation \cite{m93} introduces replicated hidden source labels, permutation invariance and matching marginal constraints, turning the impossibility tests into PSD optimization. Its original necessary conditions and subsequent convergence theorems must be kept distinct. Bilocal completeness in \cite{m79} reconstructs the mixed model using factorization and a GNS compression. The convergence theorem in \cite{m78} imposes specific norm and rank hypotheses; it is not unconditional tensor-network completeness. Recent preprint \cite{m77} treats source-transfer hierarchies for rooted finite source-party trees with corresponding CP transfer structure, and flat extraction with extra hypotheses. These are typed network results, not universal solutions to gluing orthomodular structures around cycles.

For sparse polynomial optimization, let $C_v\subseteq\{1,\ldots,g\}$ be variable cliques with a tree ordering and running-intersection property. A sparse relaxation contains moment variables only for words within a clique, identifies moments for overlap words, and imposes local PSD and localizers. It need not provide moment values for every mixed word across cliques. The sparse positivity theorem \cite[Theorem 3.3]{m17} gives a certificate under the paper's Archimedean and running-intersection assumptions, and Theorem 4.2 gives an exact finite GNS reconstruction with its sparse flatness and overlap irreducibility. Corollary 5.13 concerns sparse constrained eigenvalue exactness (not a trace theorem); Theorem 6.1 treats finite convex combinations of normalized traces. Failure without irreducibility is explicitly discussed in that paper. The example explains why arbitrary overlap marginal agreement cannot justify identifying the full overlap algebra.

Term sparsity \cite{m38} instead uses support graphs of words in the objective and constraints, forming iterative chordal-closure PSD blocks at one given order. With the specified closure rules the stabilization may equal the dense relaxation of that same order; this does not imply reaching the physical optimum. Algorithmic sparse SDP assembly \cite{m75}, cyclic support analysis \cite{m84}, and symmetry reduction \cite{m74} control the computational size of constraints, not the model-theoretic existence theorem. There is therefore no reason to infer a degree bound from either low treewidth of a support graph or exactness of a fixed-order term reduction.

\section{Quantum information and computational boundaries}
Bell correlations with Alice and Bob projection measurements use the additional hard commutation relations $[E_{a|x},F_{b|y}]=0$ in a commuting model. A vector state gives probabilities $L(E_{a|x}F_{b|y})$. NPA \cite{m92,m40} supplies successively stronger finite constraints; all-level feasible solutions yield commuting projection models rather than automatically tensor-product finite-dimensional models. For fixed finite scenarios the all-orders limiting correlations are $C_{qc}$ (commuting models), not generally $C_{qa}$ (closure of finite tensor-product correlations $C_q$). Across finite scenarios neither inclusion in $C_q\subseteq C_{qa}\subseteq C_{qc}$ is universally equality, written $C_q\subsetneq C_{qa}\subsetneq C_{qc}$ at the level of the model classes: the first separation is established by Slofstra \cite{m9}, the second by MIP*=RE \cite{m13}. The NPA rank-loop criterion in \cite[Theorem 10]{m40} extracts a finite-dimensional representation when the specified rank stabilization occurs; it is not an unconditional finite-termination theorem. The halting reduction of \cite[Theorem 12.6, Corollary 12.9]{m13} concerns the tensor-product entangled value with gap $1$ versus at most $1/2$, not a claim about the commuting value of that same game. A CHSH upper bound illustrates the linear algebra:
\[
 A_0(B_0+B_1)+A_1(B_0-B_1)=T,
 \qquad
 T^2=4I-[A_0,A_1][B_0,B_1].
\]
Here $A_i^2=B_j^2=I$ and cross-party commutation are required. Because the commutators have norm at most two, $\|T\|\le2\sqrt2$. The bound is attained by standard two-dimensional Pauli observables on an entangled state. This example has a simple finite certificate, but says nothing about a fixed degree for arbitrary games. The commuting polynomial motivation in \cite{m71} is correctly distinguished from tensor semantics after \cite{m13}. Finite-dimensional moment spaces add the linear identities of a chosen carrier and rank profile \cite{m100,m72}; they are not merely stronger levels of the unrestricted NPA hierarchy, since the intended model class is smaller.

The game algebra framework \cite{m7,m19} encodes perfect strategies in unital *-algebras. Algebraic zero relations, vector annihilation, and traces depend on the chosen game type. The Nullstellensatz of \cite{m19} provides a precise SOS/ideal criterion for commuting games, with simpler algebraic certificates in a specified toric subclass. Approximate synchronous correlations \cite{m8,m10} are tied to tracial representations and approximation by matrix traces. The nonclosure construction \cite{m9} and \cite{m13} show why exact finite, closure and commuting sets cannot simply be identified. Their implications are about particular model classes and promise problems, not proofs that arbitrary OML equations are undecidable.

The optimization subject includes factorization rank \cite{m49}, entanglement dimension \cite{m56}, and tracial rank parameters of graphs \cite{m29}. These ask about the size or type of a model rather than simply whether a specified functional is positive. Matrix identities of fixed carrier size permit additional linear constraints on moments, and flat tracial optimizers can provide upper witnesses. Dimension-free entanglement detection for multipartite Werner states \cite{m48} uses permutation witnesses and multilinear trace polynomials, exploiting the symmetry and not providing a general entanglement test of fixed degree. Approximation algorithms \cite{m31} and hardness results \cite{m30} have precise objective, model class and promise-gap assumptions; a constructive approximation factor does not contradict an undecidable exact or stronger-gap question.

\section{Completeness, decision theory and effective bounds}
For a universal projection presentation with finitely many rational relations and objective polynomial, positivity and representation may pose distinct algorithmic problems. A fixed finite matrix size reduces the exact feasibility of all polynomial relations and PSD inequalities to a real-closed-field formula (split complex entries into real and imaginary parts). Its decision procedure does not enumerate or bound the dimension. The finite-dimensional noncommutative moment reconstruction in a fixed relation-free tuple is stronger than one might expect: arbitrary fixed-degree scalar moments have an exact finite projector model, as proved later. Adding global hard relations changes that property.

For residual finite-dimensional C*-algebras, norm approximation by finite representations supplies one half of a computational norm algorithm; the SOS upper estimates combine with this for particular effective group presentations \cite{m1}. The general hypergraph algebra problems \cite{m3,m4} show that there are no corresponding unrestricted algorithms: different questions about nonzero models, finite representations, traces and norm computability have their own reductions. A uniformly computable bound on feasible model dimension would trivialize an unbounded search in such a setting; before asserting impossibility for a restricted class one must check that the hard instances actually fall in that class. The author's high-girth finite OMP constructions give different obstructions, namely explicit relaxation gaps at every prescribed degree on varying sources. They amount to a concrete impossibility of a universal order bound in that family, not to an undecidability proof for an unrelated class.

A general hierarchy convergence proof often gives no rate. Conversely, for one finitely generated C*-algebra with effective faithful-state moment access, generalized eigenvalue tests can produce converging upper bounds on the spectral minimum, as in \cite{m99}. For a separating increasing sequence of states $\phi_d$ and word list $W_d$, define
\[
 \lambda_d=\sup\{\lambda:[\phi_d(u^*(f-\lambda)v)]_{u,v\in W_d}\succeq0\}.
\]
These bounds descend to the abstract spectral minimum under the hypotheses of their theorem: a summable faithful combination of states separates any negative spectral part using polynomial-vector testing. This is complementary to SOS lower bounds. The computational gain relies on effective moments of the prescribed states and cannot be imported into a universally undecidable problem by postulating such access.

Polynomial differential constraints illustrate a different extension of bounded NPO. In \cite{m98} the operator ODE is translated into a time-integrated functional and endpoint constraints using a polynomial derivation, then an Archimedean representation/reconstruction theorem obtains equality of the NPO and differential optima. This is an exact all-order result with its bounded analytic solution assumptions; it does not provide a finite universal ODE horizon or an unconditional result for unbounded generators. Likewise nc first-order optimality conditions \cite{m73} strengthen relaxations under constraint qualifications including Archimedean matrix-concave constraints and specified strict feasibility/independence. Ordinary differentiability of an objective alone is not enough to apply their strongest KKT certificate.

\section{Duality and relationships with other algebraic structures}
The GNS assignment turns a pointed positive functional into a cyclic representation, unique up to pointed unitary equivalence. Restriction along a unital *-homomorphism gives the corresponding cyclic subrepresentation of the pulled-back state. This provides a contravariant relationship between state spaces and algebras; it is not an equivalence for arbitrary affine state-space maps unless suitable matrix order and algebraic reconstruction data are supplied. The Choi-style positive block witness, the operator-system matrix range, and the pencil dual all retain matrix-valued data; they occupy the level of complete positivity. The cyclic quotient is a different duality, relating traces to cyclic polynomial classes rather than to the full operator system.

An OMP weak representation asks for orthogonal sums and complements to be preserved. A strong Hilbert lattice embedding additionally preserves meets, joins and injectivity. Operator product equations can encode order and orthogonality, but nonorthogonal lattice meets cannot generally be replaced by a bounded-degree word identity. Angle gaps give one exact polynomial inequality route for a prescribed meet; the next sections show where it is valid and where finite exact transfer fails. An abstract OML equational identity is also different from a free polynomial identity, because joins in an infinite Hilbert space include topological closure. Consequently an algorithm for one polynomial moment presentation cannot automatically decide the free OML word problem or Harding--Wang Problem 4. The general question of Hilbert representations under appropriate embedding notions (Problem 8) remains unsettled despite the exact classes and obstructions below.

\section{Spectral gap and exact meets}
\begin{proposition}[Uniform operator gap certifies a prescribed meet]
For projections $p,q,m$ on a Hilbert space, if $m\le p,q$ and $pqp\le m+(1-\delta)(p-m)$ with $0<\delta\le1$, then $m=p\wedge q$. Conversely if $m=p\wedge q$ and $pqp$ has norm at most $1-\delta$ on $\mathrm{ran}(p)\ominus\mathrm{ran}(m)$, the inequality holds.
\end{proposition}
\begin{proof}
Every $\xi$ in $\mathrm{ran}(p)\cap\mathrm{ran}(q)$ satisfies $pqp\xi=\xi$. The inequality implies $\|\xi\|^2\le\|m\xi\|^2+(1-\delta)\|(p-m)\xi\|^2$, forcing $(p-m)\xi=0$. As $m$ is already a lower bound, equality follows. For the converse compress to orthogonal $m$ and $p-m$ blocks, using $pqp\,m=m$ and self-adjointness.
\end{proof}
The prescribed meet-gap mechanism is legitimate in exact operator semantics. A localizing PSD certificate of finite degree is not the same as proving universal gap. Infinitely many principal angles may tend to zero, so the gap is not automatic.
\section{The author's fixed-source criterion and uniform obstruction}
Problem 8 v0.9 \cite{hig8} provides the results below in Sections 2--3 and 9--11. Theorem 2.1 concerns a fixed finite OMP $P$ with relations $p_0=0,p_1=I$, $p_a^2=p_a=p_a^*$, $p_{a'}=I-p_a$, and $p_ap_b=0$, $p_{a\oplus b}=p_a+p_b$ for orthogonal pairs. An order-$r$ moment is a real normalized symmetric functional on words of degree at most $2r$ that is nonnegative on squares of polynomials of degree at most $r$ and kills admissible two-sided relation multiples. Faithful weak Hilbert embedding in the author's injective orthosum convention exists exactly when one $\delta>0$ works for every $r\ge2$ with an order-$r$ moment satisfying
\[
 L((p_a-p_b)^2)\ge\delta
\]
for every distinct pair of labels. Moments for different $r$ need not have consistent overlapping coefficients.

The contraction identity for words of length below $r$ and Cauchy--Schwarz bound all moments of length at most $2r$ in $[-1,1]$. A diagonal subsequence over the countable word set yields a positive all-orders functional satisfying the ideal; its GNS representation realizes the relations and the vector detects every difference by the gap. Conversely average finitely many vector states detecting each distinct pair of a faithful model. Because the source is finite, the minimum squared separation is positive. The theorem gives exact fixed-source weak embedding with all orders, not order reflection or stronger lattice embedding unless additional tests are inserted. The author credits standard compactness and GNS.

Theorem 3.1 is the contrasting negative uniform-degree result: for every integer $r\ge2$ a finite OMP $P_r$ of $O(r^2)$ elements with only three-atom Boolean blocks has a scalar projection model but no faithful weak Hilbert embedding, and a rational order-$r$ moment with every pair gap at least $5/24$. This does not contradict Theorem 2.1 because the source varies with $r$. The proof uses a planar cubic graph with dangling edge; its projection must be $1$ in all genuine representations by parity on reflections $1-2p_e$. A low-degree sign functional uses small cut shores and rank-one positive Gram factors in cut-space cosets. A finite matching gadget converts parity constraints into ternary partition relations. Its explicit frequencies supply the positive gap even though the dangling edge must collapse.

Theorem 10.1 joins three such branches at a new central vertex, forcing three incompatible unit projections. It retains rational commutative order-$r$ moments with gap $5/36$ and has no nonzero unital projection model. Theorem 11.1 constructs a high-girth family: for each $r,m,g_0$, a finite cubic-star OMP of size $O_{m,g_0}(r^2)$ has a strictly positive ordinary state, local order/orthogonality-reflecting Boolean models on every set of at most $m$ named elements, block girth at least $g_0$, and an order-$r$ rational commutative moment with gap $5/72$, but no nonzero unital Hilbert projection model. Hence increased locality and girth, fixed separation and chosen finite order together do not yield a global representation. The matching-gadget proof and constants are in the primary document; their optimality is not asserted.

An immediate optimization consequence addresses Problem 3: in each source of Theorem 3.1 maximize $L((p_b-1)^2)$ for dangling event $b$. Every genuine representation has value zero because $p_b=I$; a genuine scalar model exists so the optimum is zero, not undefined. The degree-$r$ relaxation has value at least $5/24$ by the pair-gap certificate. This yields a uniform nonzero relaxation gap over varying unrestricted graphs. It does not establish the gap for a fixed tree or simple cycle; the incidence obstruction uses global relations. A uniform-degree theorem must impose a genuine restriction excluding this construction.

\subsection{Contemporary scope of the embedding and finite-test problem}
Harding--Wang's Problem 8 \cite[p. 11]{HW} asks for a characterization of OMPs embeddable as OMPs into a Hilbert lattice. We distinguish injective preservation of bounds, complement and orthogonal sums (weak embedding, the convention in the fixed-source results) from preservation and reflection of order or orthogonality, when these additional conditions are required, and from a strong bounded ortholattice embedding. Existence of a nonzero projection model is weaker still. General classification remains unsettled; this is not a claim that no undecidability result is known.

Sun's 23 December 2026 preprint \cite{sun26} explicitly credits Higuchi's fixed-source and finite-test constructions. Its Proposition 2.1 gives the all-order compactness test and associates arithmetical complexity upper bounds to different model predicates. Its principal embedding complexity claims (Theorems 1.2--1.3 and Section 16) include height-three strong and weak embedding $\Pi^0_1$-hardness, finite-dimensional weak embeddability $\Sigma^0_1$-complete, and unrestricted weak and strong embeddability upper bounds $\Sigma^0_2$ and $\Sigma^1_1$, respectively. We treat those as claims of the retrieved preprint, not independently verified theorems. Its Theorem 1.5 and Section 15 claim a materially stronger variable-source obstruction than a chosen-degree family: for any total computable function $f$ of table size $n$, arbitrarily large simple height-four OMLs without a projection model admit positive tracial moments of order $\max(2,f(n))$, with values in $4^{-|w|}\mathbb Z$ at words $w$ and pair gap at least $1/4$. The claimed local Boolean models match the corresponding moments through degree three on subsets of size at most $\lfloor\alpha n\rfloor$, $0<\alpha<3/230$, and through degree two for $\beta<1/46$. Proposition 15.4 claims that the tracial length-four commutator condition $m(p_ap_bp_ap_b)=m(p_ap_b)$ on every pair, at order at least $\max(2,n/2)$, forces a scalar model. The proof of Proposition 3.3 is separately checked below; the complexity and finite-test claims require full independent verification before being used as established dependencies. In contrast, Higuchi's published results reviewed above explicitly construct families at each prescribed degree with bounds quadratic in the degree and specified pair gaps $5/24$, $5/36$, $5/72$; they do not establish nonexistence of every computable size-dependent order bound. The two forms of results, and the different input classes, should not be conflated.

\section{Flat local gluing and a multiplicity criterion}\label{sec:tree}
Flatness may mean equality of consecutive matrix ranks or admit a later flat extension. The applicable theorem must ensure all projection relations descend to GNS operators, not merely a finite rank Gram factorization. Suppose first that each local flat datum extends to a genuine finite-dimensional pointed representation $(\pi_v,H_v,\xi_v)$ of a finite-dimensional unital C*-algebra $A_v$ generated by local projection symbols. Prescribe faithful injective maps of finite-dimensional $D_e$ into adjacent algebras and demand local vector states coincide on each full edge algebra. Agreement on truncated edge words suffices only if they span the actual edge algebra.

\begin{proposition}[Finite exact state gluing on trees]
Given a finite tree of finite-dimensional unital C*-algebras with faithful edge-algebra inclusions and pointed representations whose states agree on each full shared edge algebra, a finite-dimensional joint representation faithful on every vertex algebra, with one vector restricting to those local states, exists if and only if faithful vertex traces agreeing on every edge exist.
\end{proposition}
\begin{proof}
Necessity is given by the normalized trace of a faithful finite joint representation. For sufficiency solve the rational linear trace constraints in the values on minimal projections of simple summands, obtaining positive integer multiplicities $m_{vj}$ after clearing denominators. Their restrictions to every shared $D_e$ have exactly matching multiplicities. Enlarge the given local pointed representation to $N m_{vj}$ multiplicities with common sufficiently large $N$, preserving its original representation and cyclic vector as a reducing summand. For any edge $e=vw$, the $D_e$-cyclic subspaces of the two distinguished vectors are pointed isomorphic, because they induce the same scalar state. Their orthogonal complements have matching $D_e$ multiplicities, after subtracting equal multiplicities from the full representations. Choose an intertwining unitary extending the pointed identification. Induct along a rooted tree, identifying all enlarged representations on one carrier. The unitaries identify every edge and the distinguished vector. Positive multiplicities ensure vertex faithfulness.
\end{proof}
The result preserves prescribed local algebra relations and states. It does not say local flat scalar data alone ensure the edge embeddings are faithful and isomorphic. A scalar restriction sees only its cyclic subspace; an edge projection may kill the distinguished vector but act nontrivially on another local trajectory. In a second model the same state data may arise from an edge projection globally zero. Identifying the actual generated edge algebras then fails even though scalar restrictions agree. One must distinguish extending vector states to freely chosen representations from preserving all \emph{specified} operator relations and faithful local algebras. The proposition concerns the latter with the extra hypotheses. If $k_{vj}$ are input representation multiplicities, choose $N\ge\max_{v,j}\lceil k_{vj}/m_{vj}\rceil$, giving common dimension $N\sum_j d_{vj}m_{vj}$. The hard step is detecting compatible edge algebras and their state restrictions from truncated data. Matching finite Gram matrices alone does not identify ambient modules.

\section{Exact scalar/matrix obstruction at the minimal level}
Without fixed matrix data, scalar positive $L$ always yields the matrix-valued CP functional $L I_k$. Therefore the existence of a scalar-only moment cannot distinguish any matrix-valued extension. With additional labels prescribed, the following exact elementary obstruction is available.
\begin{proposition}
Finite projection-partition relations admit prescribed $M_2$-valued moments through degree two whose diagonal scalar functionals are genuine separated Hilbert moments but whose block matrix moment is not positive at word degree one.
\end{proposition}
\begin{proof}
Take three binary contexts in horizontal sum and realize their marked rays on $\C^2$ by Bloch directions $(1,0,0),(0,1,0),(3/5,0,4/5)$. Let $\pi$ be word evaluation and set $L(w)=\pi(w)^T$ for all words of length at most two, extending linearly. It is normalized, *-preserving and kills admissible relation multiples. The two diagonal scalar functionals are genuine vector states at $e_1,e_2$. Ray probabilities lie in $[1/10,9/10]$ in both coordinates. The square of the difference of two distinct rank-one projections is a positive scalar times $I$ because $(n\cdot\sigma-m\cdot\sigma)^2=\|n-m\|^2 I$. The pair gap is at least $1/10$ including bounds, since distinct signed directions have dot product at most $4/5$.
The three directions span $\R^3$, so the word-degree-one space contains all of $M_2$. Choose linear combinations $u_1,u_2$ of those words with $\pi(u_i)=e_{1i}$. Then the matrix $[L(u_i^*u_j)]=[e_{ji}]$ is the swap operator on $\C^2\otimes\C^2$, negative on its antisymmetric unit vector. Hence block PSD fails.
\end{proof}
This is size $2$ and ordinary word order $1$; size $1$ is scalar positivity and order zero only the normalized unit. If the convention starts at $r\ge2$, prescribe transpose moments at all degrees and fail by principal block compression at the first permitted level. Note that mixed matrix-valued products are fixed; if only first moments of the projections were specified, a different model using their transposes could realize a genuine CP functional. The first-level phenomenon is elementary; the next proposition proves arbitrary delay even with every scalar compression genuine at every order. The residual concerns fixed-carrier or prescribed-data minimum failure level. Known complete-positivity theory, not priority, underlies the construction.

\subsection{Delayed failure under all scalar compressions}
\paragraph{Exact semantics.} The order-$d$ block associated with a complex linear map $F$ and a tuple of projections consists of $[F(u^*v)]_{u,v\in W_d}$, where $W_d$ is the list of words of length at most $d$ in the chosen generators, including $1$. This is a word-filtration test, not the unrestricted notion of $d$-positivity of a linear map. If the complementary outcomes are also letters, the corresponding degree-$d$ spans are unchanged. Positivity of this whole block implies the same test for every finite linear combination of these words. A full positive unital map supplies genuine scalar states by compression with every unit vector, whether or not it is completely positive.
\begin{proposition}[Arbitrarily delayed word-block failure]
For every integer $r\ge1$ there are a finite-dimensional complex $*$-algebra $A_r$, two generating projections $p,q$, and a positive unital map $F:A_r\to M_2(\C)$ such that:
\begin{enumerate}
\item for each unit vector $a$, the compression $\varphi_a(x)=a^*F(x)a$ is a state with a finite-dimensional pointed realization;
\item for some $\delta_r>0$, every unit vector $a$ and distinct labels $x,y$ in the set $\{0,1,p,1-p,q,1-q\}$ satisfy $\varphi_a((x-y)^2)\ge\delta_r$;
\item the full order-$r$ matrix-valued word Gram block is positive semidefinite;
\item some word Gram block at order at most $6r+6$ is not positive semidefinite. In particular $F$ is not completely positive.
\end{enumerate}
All input projections and map coefficients may be chosen rational in the standard matrix entries. The number of binary contexts and the size of the output matrices are fixed. The input algebra dimension is allowed to increase with $r$.
\end{proposition}
\begin{proof}
Put $m=2r+1$, choose $t_0=1$ and $t_j=j+1$ for $1\le j\le m$, and let
\[
 A_r=\bigoplus_{j=0}^{m} M_2(\C),\qquad
 p_j=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 q_j=\frac1{1+t_j^2}\begin{pmatrix}1&t_j\\t_j&t_j^2\end{pmatrix}.
\]
These are real symmetric projections. Set $p=(p_j)_j$, $q=(q_j)_j$. In every summand $p,q$ and their complements are distinct rank-one projections. Define the central word polynomial
\[
 c=pqp+(1-p)(1-q)(1-p),\qquad a_j=(1+t_j^2)^{-1}.
\]
Its value in summand $j$ is $a_j I_2$. All $a_j$ are distinct. The Lagrange polynomials in $c$ give the central summand units. Inside each summand $p$ and $pq(1-p)$ give a diagonal matrix unit and a nonzero multiple of an off-diagonal matrix unit, hence, with their adjoints and the identity, they generate the entire matrix algebra. Thus $p,q$ generate exactly $A_r$.

For a parameter $\epsilon\in(0,1)$ to be chosen, define
\[
 F(x)=\frac{1-\epsilon}{m}\sum_{j=1}^m \operatorname{tr}_2(x_j)I_2+\epsilon x_0^{\mathsf T},
\]
where $\operatorname{tr}_2$ is the normalized matrix trace and transpose is complex linear. Each summand map is positive unital and so is their convex combination. Every scalar compression is consequently a normalized positive functional on the finite-dimensional algebra; its finite-dimensional GNS model gives the claimed pointed realization. For every distinct pair of marked labels $x,y$, the difference in each good summand is nonzero and $\operatorname{tr}_2((x_j-y_j)^2)>0$. Let $\delta_r$ be the minimum over the finite set of pairs of $(1-\epsilon)m^{-1}\sum_{j=1}^m\operatorname{tr}_2((x_j-y_j)^2)$; it is strictly positive. The remaining transpose term is positive on squares. This proves the uniform scalar-compression separation.

Let $W_r=(w_i)_{i=1}^N$ be the word list. For each polynomial $f$ of degree at most $r$, every entry of $f(p(t),q(t))$ can be expressed with common denominator $(1+t^2)^r$ and numerator of degree at most $2r$: multiplication by a $q$ contributes at most two numerator degrees and one denominator, while $p$ is constant. Padding denominators preserves the bound. Thus if $f$ vanishes at all $m$ good parameters, it vanishes also at $t_0$, since a polynomial of degree at most $2r$ with $2r+1$ distinct roots is zero. Coefficients may be complex.

Define Hermitian blocks
\[
 G_{ik}=m^{-1}\sum_{j=1}^m\operatorname{tr}_2(w_i(j)^*w_k(j))I_2,
 \qquad B_{ik}=(w_i(0)^*w_k(0))^{\mathsf T}.
\]
For $v=(v_i)_i\in (\C^2)^N$ one has
\[
 v^*Gv=\frac1m\sum_{j=1}^m\sum_{\beta=1}^2\operatorname{tr}_2\left(
 (\sum_i (v_i)_\beta w_i(j))^*(\sum_k (v_k)_\beta w_k(j))\right)\ge0.
\]
If $Gv=0$, then for each good $j$ and coordinate $\beta$ the polynomial $\sum_k(v_k)_\beta w_k(j)$ vanishes. Interpolation gives the same at $0$. Hence for every $i,\alpha$,
\[
 (Bv)_{i\alpha}=\sum_{\beta=1}^2\left(w_i(0)^*\sum_k(v_k)_\beta w_k(0)\right)_{\beta\alpha}=0.
\]
It follows that $\ker G\subseteq\ker B$. Let $\lambda>0$ be the least positive eigenvalue of $G$ (it is nonzero, as the word $1$ occurs). On the orthogonal complement of $\ker G$, $G\ge\lambda I$ and $B\ge-\|B\|I$; both vanish on $\ker G$ and preserve its orthogonal complement. Choose a rational $\epsilon>0$ with $\epsilon<\lambda/(\lambda+\|B\|+1)$. Then $(1-\epsilon)G+\epsilon B\succeq0$. This is precisely the full order-$r$ test for $F$.

For failure choose the selector
\[
 z=\prod_{j=1}^{m}\frac{c-a_j}{a_0-a_j},\qquad
 f_1=zp,\quad f_2=2zp q(1-p).
\]
The values of $z$ are $I_2$ on summand $0$, zero elsewhere. Since $t_0=1$, the values of $f_1,f_2$ at the bad summand are respectively $e_{11},e_{12}$; both vanish elsewhere. Therefore $[F(f_i^*f_k)]_{i,k=1}^2=\epsilon[e_{ki}]_{i,k=1}^2$ is the swap operator multiplied by $\epsilon$, with eigenvalue $-\epsilon$ on the antisymmetric unit vector. Each $f_i$ has degree at most $3m+3=6r+6$. If the full word block at that order were positive, its compression to these linear combinations would be positive, a contradiction. The coefficients are rational by construction, including the strictly small rational $\epsilon$.
\end{proof}
\paragraph{Scope and effective construction.} The rational $\epsilon$ can be found by testing $1/2,1/4,\ldots$ for exact PSD of the displayed rational block, with termination guaranteed by the proof. For every fixed $r$ the source is generated by two binary contexts, rather than by an increasing number of abstract event labels. The full positive-map test and the word-order test have different quantifiers. The first failing word degree is finite and exceeds $r$; the construction does not identify its exact minimum for fixed data. All scalar compressions are genuine at all orders, not merely the two diagonal marginals. The negative block is a prescribed mixed matrix-valued datum, not nonexistence of any scalar-compatible choice of matrix data. In particular an alternative lift such as $L(\cdot)I$ is not ruled out. The output effects $F(p),F(q)$ need not be sharp. If sharp outputs are required, additional multiplicative-domain constraints change the problem. No obstruction to the finite-dimensional representation of the source algebra is claimed.

\paragraph{Prior work and evidence.} The universal two-projection algebra has the continuous matrix-fiber description of Raeburn--Sinclair \cite[Theorem 1.3, pp. 279--280]{raeburn} (credited there to Pedersen); the transpose compression is the familiar Choi matrix witness \cite{choi75}. The displayed proof constructs the separating central polynomial and the Gram kernel containment explicitly. The supporting unpublished proof has been independently checked; this combination is not asserted to have worldwide priority.

\section{Polynomial gap and all-order strong embeddings}
For a finite OML with one label $p_a$ per element impose projection and weak-sum relations, and lower-bound relations $p_c p_a=p_c=p_c p_b$ for each $c=a\wedge b$. Require the exact polynomial inequality
\[
 p_a p_b p_a\le p_c+(1-\gamma)(p_a-p_c),\qquad 0<\gamma\le1.
\]
Every Hilbert representation fulfilling it has meet exactly $p_c$ by the earlier proposition. Join relations follow by complement. Additional nonorder tests can be imposed as positive margins of scalar squared norms of $(1-p_b)p_a$ on an average of designated witnesses.
\begin{proposition}[All-order gap criterion]
For a fixed finite OML, equivalent conditions are: (i) a faithful strong Hilbert embedding in which every binary meet has prescribed positive spectral gap $\gamma$; (ii) for every sufficiently large moment level there are normalized positive moments satisfying admissible projection, orthosum, and indicated lower-bound relations, localizing PSD inequalities for those gaps, and positive pair-separation margin $\delta$ independent of level.
\end{proposition}
\begin{proof}
From (i), average finitely many vector states distinguishing the labels; all positive operator inequalities hold and the minimum pair gap is positive. Truncate at each order. Conversely projection relations give uniform word bounds as in P8 Theorem 2.1. A diagonal limit is positive, satisfies all relation multiples and localizing inequalities, and retains gaps. Its bounded projection GNS representation realizes the relations. The localizing inequalities say the quadratic forms of the gap operators are nonnegative on all polynomial vectors; these are dense, and each gap operator is bounded self-adjoint, so it is positive. Thus all meets are exact, joins follow by complement, and pair gaps give distinct labels.
\end{proof}
Every finite-dimensional faithful strong embedding has a positive minimum gap over finitely many pairs because the compression $p_ap_bp_a$ off the true meet has no eigenvalue one and finite spectrum. Infinite-dimensional embeddings need not have any positive gap. The exact finite-OML all-pair classification is proved next; for nonmodular finite OMLs the genuine residual concerns prescribed proper subsets of positive-gap pairs, not existence of an all-pair gap model.

\subsection{All-pair gap for finite OMLs: a settled structural classification}
The all-pair condition in the preceding proposition is much more restrictive than localized constraints on a partial relation diagram. It has an exact classification. The structure theorem for finite modular ortholattices (MOLs) is established: see Herrmann \cite[Fact 6.4]{herrmann22}, using finite projective-space decomposition and Baer's polarity theorem. Sun's recent preprint \cite[Proposition 3.3]{sun26} also proves the finite-dimensional equivalence by an elementary rank-three argument; that proposition has been independently checked, without validating the preprint's other results. We include the argument, in particular to establish the exact target-dimension and gap consequences, not as a priority claim.

\begin{proposition}[Finite OML classification by all-pair gap]
For a finite nontrivial OML $L$, the following are equivalent:
\begin{enumerate}
\item $L$ is modular;
\item $L$ embeds strongly into a finite-dimensional real (equivalently complex) Hilbert lattice;
\item $L$ embeds strongly into a Hilbert lattice with strictly positive Friedrichs gap for every pair of elements.
\end{enumerate}
The least possible finite dimension is the height of $L$ (number of strict steps in a longest chain). In (2) a simultaneous rational squared-gap lower bound can be computed from the rank-two factors.
\end{proposition}
\begin{proof}
If every pair in the image has positive gap, all algebraic sums of image subspaces are closed. The strong image is consequently closed under algebraic sums and intersections, so is a sublattice of the modular lattice of all linear subspaces of the Hilbert space (without a closedness restriction). Thus (3) implies (1). The implication (2) to (3) follows from finite-dimensionality and the finitely many pairs. Each strict inclusion in a chain of image subspaces increases dimension by at least one.

For the converse, a finite modular lattice has a rank function satisfying
\[
 h(a)+h(b)=h(a\wedge b)+h(a\vee b).
\]
Indeed the intervals $[a\wedge b,a]$ and $[b,a\vee b]$ are isomorphic by the modular law, and finite modular intervals are graded: comparing distinct coatoms by their common meet and inducting gives equality of maximal chain lengths. Every element of the finite OML is a join of atoms, by induction using the orthomodular splitting of a proper lower bound. Call rank-two elements lines. Suppose two lines containing at least three atoms intersect in a point. Their join $z$ has rank three; the rank formula implies unique joins of distinct points and unique intersections of distinct lines in $[0,z]$. There are four points in general position: choose two points different from the intersection on each line. For any distinct lines $l_1,l_2$ in this interval there exists a point exterior to their union. If the chosen four are not already exterior, two must lie on each line, since no three are collinear. Joining the two disjoint cross-pairs yields two lines whose intersection is exterior to both $l_1,l_2$ (otherwise their common point would coincide with two distinct chosen points on one original line). Projection from an exterior point establishes a bijection between the points of $l_1$ and $l_2$. All lines therefore have the same number $h+1$ of points, with $h\ge2$.

The relative orthocomplementation $u\mapsto z\wedge u^\perp$ of $[0,z]$ takes each point to a line not containing it. Let $C$ be the incidence matrix whose entry $(a,b)$ equals one if point $a$ belongs to the relative complement of point $b$, and zero otherwise. It is real symmetric with diagonal zero and constant row sum $h+1$. Distinct point-complement lines intersect at exactly one point. Hence $C^2=hI+J$, where $J$ is the all-ones matrix. On the constants $C$ acts by $h+1$; on their orthogonal complement the eigenvalues are $\pm\sqrt h$. The trace-zero equation would give $h+1=-m\sqrt h$ for some integer $m$. If $h$ is not a square this is impossible, and if $h=k^2$, $k\ge2$, it would give $k\mid k^2+1$, again impossible. The supposed intersecting long lines cannot occur.

Any two nonorthogonal distinct atoms belong to a line with at least three atoms: in their rank-two join, the relative complement of one is not the other. Thus the lines of length at least three and the atoms that lie on none form a disjoint family of orthogonal factors $z_i$. Each point lies in exactly one, and any point of one is perpendicular to every point of another. The $z_i$ sum to $1$ because every point is included. Every $x$ is the join of its restrictions $x\wedge z_i$ by atomisticity. Conversely, if $y_i\le z_i$, then $(\bigvee_i y_i)\wedge z_j=y_j$ by modularity and orthogonality of the other factors. Consequently $L$ is the direct product of the orthocomplemented intervals $[0,z_i]$, which have rank one or two; complement is componentwise relative complement by orthogonality and De Morgan's identities.

Use one orthogonal coordinate for each rank-one factor. If a rank-two factor has $2n$ atoms, pair them by complement and assign the $2n$ equally spaced rays of angles $j\pi/(2n)$, $0\le j<2n$, so paired atoms are $n$ steps apart. They are distinct rays in one real plane, all distinct ray meets are zero and joins are the full plane, and complements match. Complexification retains these properties. Orthogonal direct sums give a strong embedding of the product into dimension $\sum_i h(z_i)=h(1)$, achieving the chain lower bound. The largest reduced squared cosine for distinct nonorthogonal rays is $\cos^2(\pi/(2n))$, with all commuting comparisons having cosine zero. A direct sum of these factors has reduced cosine given by the maximum of the factor cosines. Thus the squared-gap bound is at least $\sin^2(\pi/(2n_{\max}))\ge 1/n_{\max}^2$ by concavity of sine on $[0,\pi/2]$ (if there is no rank-two factor use gap $1$).
\end{proof}
This resolves the finite-OML all-pair gap-bearing class: exact existence is equivalent to the decidable finite-table condition of modularity. In particular, no nonmodular finite OML can have all-pair positive Friedrichs gaps even in infinite dimension. A finite \emph{partial} lattice relation diagram, as in the fixed-source example below, need not be a whole OML and does not contradict this theorem.

\subsection{Forced nonclosed sums from modular defects}
There is a concrete invariant of finite OML tables that any strong embedding must respect.
For $x\le z$ with $(x\vee y)\wedge z > x\vee(y\wedge z)$, write $X,Y,Z$ for the image subspaces in a strong embedding. If $X+Y$ were closed, then
\[
 (X\vee Y)\wedge Z=(X+Y)\cap Z
 =X+(Y\cap Z).
\]
The second identity is the modular law for linear subspaces since $X\subseteq Z$. The left side is closed, so the right side is also the closed join $X\vee(Y\cap Z)$, contradicting the preserved strict inequality. It follows that $X+Y$ must be nonclosed. The computable table of unordered pairs $(x,y)$ participating in such defects, together with their simultaneous complements (by complement duality of Friedrichs cosines), is a mandatory zero-gap set in every strong model. This is an obstruction, not a complete classification of all pairs necessarily having nonclosed sums. A substantive remaining question for an actually strongly embeddable finite nonmodular OML is whether further pairs are forced to have zero gap, and whether one may impose positive gaps on a prescribed proper subset of the other pairs while retaining all exact lattice joins. Localizers alone cannot encode the exact nonclosed joins in this residual question.

\section{Fixed-source obstruction with uniform angles}
A stronger and conceptually distinct result of the unpublished proof record \cite{frt21} gives one fixed finite lattice relation diagram for which scalar projection moments exist at all orders and are exactly realizable at each truncation in finite dimension, but no finite-dimensional model realizes the actual relations and nonzero difference. Unlike the unrestricted weak-OMP obstruction with growing inputs, the diagram explicitly imposes nonorthogonal meets and joins. We give the construction and argument to separate the scopes.

Let $p,r,s,w$ denote four closed subspaces, $q=p^\perp$, and prescribe
\[
\begin{gathered}
 w\le q,\quad w\ne q,\\
 r\wedge p=r\wedge q=0,\quad r\vee p=r\vee q=1,\\
 s\wedge p=s\wedge q=0,\quad s\vee q=1,\quad s\vee p=p\vee w.
\end{gathered}
\]
In finite dimension the equations for $r$ give $\dim p=\dim q$; those involving $s$ give $\dim s=\dim p$ and $\dim s+\dim p=\dim p+\dim w$. Therefore $\dim w=\dim q$, contradicting proper inclusion. This obstruction does not require any angle constraint.

On $H=K\oplus K$ for real or complex $K=\ell^2(\mathbb N)$ take $p=K\oplus0$, $q=0\oplus K$, and let $Ue_j=e_{j+1}$. The graphs $r=\{(v,v)\}$ and $s=\{(v,2Uv)\}$ and $w=0\oplus UK$ satisfy all relations, since the horizontal graph projections are onto and the vertical projections have closed images $K$ and $UK$. In particular every prescribed sum is closed. Put $k=0\oplus\mathbb K e_1$. For the finite labeled values $0,1,p,q,w,k,r,s$ and their complements, the Friedrichs cosines are at most $3/\sqrt{10}$. Here the Friedrichs cosine removes the common intersection from both subspaces. A verification for the graph pair uses isometries $F_rv=(v,v)/\sqrt2$, $F_sv=(v,2Uv)/\sqrt5$. Their cross operator is $A=(I+2U)/\sqrt{10}$, bounded below by $1/\sqrt{10}$ and above by $3/\sqrt{10}$; the graphs intersect trivially. For mixed complements, $s\cap r^\perp=F_s\ker A=0$ and $r\cap s^\perp=F_r\ker A^*$. The restriction of $A^*$ to $\operatorname{ran}A$ is bounded below by $1/\sqrt{10}$, using the polar decomposition of the bounded-below operator $A$. Hence the reduced cosine for both mixed comparisons is bounded by $\sqrt{1-1/10}$. Duality handles both complements. The axis part comparisons are bounded by $2/\sqrt5$ and the complementary axis parts by $1/\sqrt2$: compression of the vertical coordinate to $q,w,k$ induces an orthogonal projection on the parameter space of either graph, so its kernel is precisely the removed intersection in the complementary comparison. Axis parts themselves commute. This gives the announced bound, not a bound on every term generated outside the finite diagram.

For distinct named projections $P_A,P_B$, there is a unit vector in one of the reduced spaces, so $\|P_A-P_B\|^2\ge1/10$. Taking a finite average of detecting states over at most $\binom{14}{2}$ pairs and adding with weight $1/2$ the vector state of $(0,e_1)$ gives one state with pair margin greater than $1/4000$ and designated difference margin at least $1/2$. A finite direct sum realizes it as a vector state. The numerical constants are explicit and need not be optimal.

The exact gap encoding for a prescribed meet $M$ is
\[
 PM=QM=M,\qquad \gamma^2(P-M)-(PQP-M)\succeq0 ,
 \qquad 0\le\gamma<1.
\]
By the preceding meet proposition this is equivalent to $M=P\wedge Q$ with reduced Friedrichs cosine at most $\gamma$. Indeed for the exact meet $PQP-M=(P-M)(Q-M)(P-M)$ is positive and its norm is the squared Friedrichs cosine. For joins use the same condition on complements. This yields rational degree-three localizers with $\gamma^2=9/10$ for the fixed diagram, including any desired listed pairwise gaps by additional auxiliary exact-meet labels. The compactness proposition already proved gives exact all-orders reconstruction for this finite projection presentation; the graph construction shows that the constraints are feasible consistently at all orders.

\begin{proposition}[Finite scalar truncation realization]
For finitely many projections $P_i$ and a unit vector $\xi$, at each order $d\ge1$ there exists a finite-dimensional projection family with the same vector moments through degree $2d$.
\end{proposition}
\begin{proof}
Set $F_j=\operatorname{span}\{u(P)\xi:|u|\le j\}$. On $F_d$ take the projection $P_i'$ onto $P_iF_{d-1}\subseteq F_d$. For $v\in F_{d-1}$ the decomposition $v=P_iv+(I-P_i)v$ is orthogonal and the latter summand is perpendicular to $P_iF_{d-1}$; hence $P_i'v=P_iv$. Induction identifies all word vectors through length $d$, and splitting a word of length at most $2d$ as $u^*v$ identifies its moment.
\end{proof}
Apply this to the graph model, including all auxiliary projector labels. Each truncation even has a finite projection tuple giving identical scalar equality and localizer tests at the allowed degrees. However, its auxiliary labels need not be actual meets or joins. There is no finite family satisfying \emph{all the original relations} and the separation, as the dimension argument shows. This refutes the claim that some finite cutoff of angle-localized moment feasibility guarantees exact finite realization of the relation diagram. The all-order criterion and finite scalar-moment realization remain true. It does not refute a narrower weak-OMP-only assertion without specified nonorthogonal lattice operations. The rank obstruction and moment compactness mechanism are classical; the particular combined angle-localized witness and precise quantifiers are the contribution of the unpublished proof record.

\section{Transport and complete-order information at boundaries}
Three results from private companion proof records illuminate different limits of the moment program. They should not be conflated into a single new theorem.

First, for fixed faithful local operator representations, the separator-transport result \cite{frt12} uses one unitary group on the common carrier. Each edge specifies the set of unitaries intertwining the corresponding restrictions to its common algebra. Fix chart coordinates so that a global assignment consists of vertex unitaries; each relative edge unitary must belong to its specified transport set. For elimination of a vertex with two neighbors, its existential choice is equivalent to a product of two transport sets intersected with any existing edge set on the neighbors (with inverses dictated by orientation). The proof is simply exact existential composition, and one retains whole subsets, not only yes/no cycle flags. Width two suffices for the corresponding feasibility elimination, and adding one endpoint query uses width at most three. To separate several nonorders by individual endpoint queries one needs the stabilization hypothesis that enables direct sums without changing the prescribed reference equivalence classes; otherwise append the comparison constraints simultaneously. The sets may lie in infinite-dimensional unitary groups, so this is not general effective finite computation. The private record gives a Boolean-chart theta example with individually feasible simple cycles but no simultaneous fixed-rank model; another faithful Boolean model with different ranks exists. This is directly relevant to sparse gluing: independent overlap moment feasibility does not encode the common transport choice.

Second, the profile blindness classification \cite{frt15} uses a fixed unital C*-algebra $D$, proper closed ideals $I,J$, and vertex algebras $D\oplus D/I,D\oplus D/J$ embedded over $D$ by diagonal quotient maps. The private marked projections $p_I=(0,1)$ and $p'_J=(1,0)$ have forced order $p_I\le p'_J$ iff $I+J=D$. To see sufficiency, in $D^{**}$ use the quotient-kernel support center projections: the corresponding quotient support projections are orthogonal exactly for comaximal ideals, and provide a bidual mediator. Conversely a nonzero representation of $D/(I+J)$ yields a common representation with $p_I=1,p'_J=0$, made faithful on both algebras by direct summing a jointly faithful base model. Ordinary projection comparisons on the shared $D$ record only the projections belonging to the two ideals. In the matrix-valued continuous function case $D=M_d(C(X))$ the criterion is described by clopen saturation and yields blindness if $X$ is not zero-dimensional. This is an exact obstruction to deducing forced order from specified boundary projection profiles, not from all polynomial words of a fixed complete representation.

Third, the all-matrix-level sharp rigidity underlying \cite{frt16} is an existing theorem consequence, not a new result. Given a marked complete order isomorphism between systems containing generating projections $p_i,q_i$, use the generating unitaries $2p_i-1,2q_i-1$. Kavruk's Lemma 5.5 \cite{kavruk} extends the map uniquely to a unital *-homomorphism of generated C*-algebras. Applying the lemma to the inverse yields inverse *-isomorphisms. Therefore every marked polynomial identity is transported. It cannot be the case that all matrix levels at word length one agree but word length $r+1$ first detects a different polynomial identity, under these exact marked sharp hypotheses. The conclusion is not valid merely for finitely many tested levels, scalar moment data, or nonsharp marks. The profile study \cite{frt18} and diagram study \cite{frt24} sharpen this distinction in specified finite cases: scalar L\"uders histories can be identical while generated operator-system envelopes differ, while a Choi witness for complete-order gluing is a different datum from a joint sharp *-representation. Neither establishes general strong or weak Hilbert representation of arbitrary finite OMPs.

\section{Research map: what remains a substantive question}
A synthesis of the evidence separates several goals. Finite tracial rank is a classification problem, whereas matrix trace with exact prescribed normalization is an integer multiplicity problem. Attaining one fixed norm or one probability objective by a finite witness is different from a uniform finite SDP level for every input. All-pair angle constraints for a finite OML characterize modularity, while finite exact transfer fails even at fixed source for a finite partial lattice relation diagram. These observations identify constraints that must remain in an honest future question.

\begin{center}\small
\begin{tabular}{p{.29\linewidth}p{.31\linewidth}p{.30\linewidth}}
Task & Established boundary & Residual question\\\hline
All-order weak OMP & compactness and uniform pair margin, fixed source & general existence or decision\\
All-order gap-bearing strong diagram & exact degree-three localizer and reconstruction & all-pair case modular; exact localized positive-gap profiles\\
Finite truncation & exact scalar projection realization with no global identities & global relations on actual finite carriers\\
Sparse tree & flat/irreducible overlap results; compatible full-edge algebra tree theorem & effective data determining edge algebra and faithful synchronization\\
Cyclic trace & finite rank and flat extension, exact rational relation obstruction & quantitative rates in specific stable families\\
Matrix-valued moment & degree-one transpose obstruction & fixed-carrier or specified-data minimum failure degree; unrestricted bound fails\\
Effective hierarchy & finite-size QE, known undecidability for broad classes & genuinely bounded input classes excluding hard reductions
\end{tabular}
\end{center}
An especially promising quantitative program is to fix local dimension bounds, relation degree, a finite overlap signature, an explicit separation margin, and either a common full edge state or a specified sparse relaxation. First prove a test that recognizes the true overlap multiplication kernels, not just scalar Gram marginals. Second test whether all admissible edge algebras and inclusions can be placed into rational multiplicity models. Third study convergence degree with a uniform lower bound on the smallest retained positive Gram eigenvalue. Each step yields an actual finite model consequence only when the next step's hypothesis is established. The example \cite{frt12} shows why local cycle-by-cycle statements cannot replace joint consistency; the fixed-source obstruction \cite{frt21} excludes using only uniform angles to derive finite carrier realizability.

For nonlinear model variants one can compare two dual methods: rank-preserving extraction and positivity certificates. Sparse positivity on a vector-zero variety \cite{m64} has a left module of polynomials vanishing at the distinguished vector and a linear-pencil localizer; this is stronger than discarding all those constraints and weaker than treating them all as two-sided operator identities. Bianalytic spectrahedral maps \cite{m82} similarly carry exact certificates on prescribed hereditary analytic classes. Neither is a universal solution to constrained trace optimization, where direct block trace extraction and cyclic SOS \cite{m54,m68} remain conditional on their respective flatness hypotheses. These comparisons motivate specialized classification targets rather than restating a broad undecidability question.

\section{Author's other results and analytical constraints}
Higuchi's coordinate-equality masks \cite{mask}, Theorem A, proves RFD of universal real or complex C*-algebras generated by two projection partitions with forbidden products in a subset of a full coordinate-equality mask on alphabets of size at least five. Theorem B controls dominating rectangle sizes for a specified full-mask family. It supplies exact finite-dimensional word nonzero witnesses, not bounded moment degree or spectral gaps for meets. P8 Theorems 17.1, 18.1 and 19.1 give fixed-model finite boundary, tree bidual and cycle transport criteria, which motivate the local algebra assumptions of Problem 1 rather than following from vector moments alone.

The dimension-spectrum result gives an exact Hilbert-dimension hierarchy using three-variable lattice equations; these are not direct polynomial GNS tests for arbitrary meets. The compact-perturbation result distinguishes compact spectral-window alignment and essential codimension transport for closed/nonclosed sums. The Hilbert-ultraproduct result derives extra intersection projections from collapsing Friedrichs angles in Hilbert ultraproducts. Thus uniform gap is not a technical preference. Nevertheless, a uniform positive Friedrichs angle at every binary node does not alone guarantee an angle-preserving finite evaluation. The companion Hilbert-lattice survey \cite{hilsurvey}, Theorem on the angle-preserving finite-witness obstruction (supporting proof record FRT-004), states that for every $1/\sqrt{2}\le\alpha<1$ an ordinary finite pure ortholattice equation has an infinite-dimensional counterevaluation with all binary-node Friedrichs cosines at most $1/\sqrt{2}$ and output projection distance one, but no finite-dimensional counterevaluation whose node cosines are all at most $\alpha$. This excludes a general quantitative finite transfer, not all-dimensional operator representations with gap constraints. The angle-measure result's varying angle measures on a fixed marked lattice show incidence does not determine distribution, and the marked qubit coding result gives differing coding numbers despite identical lattice words. These observations concern their indicated hypotheses and are not claims of unrestricted moment lifting.

\section{Open questions and research directions}
\subsection{Problem 1}
\textbf{Importance: high; compatible finite-algebra tree specialization proved.} Characterize when the actual edge algebra and full state restriction are recoverable from local flat data. Derive rank and coefficient-kernel diagnostics for matching embeddings at all edges. Then apply the multiplicity theorem or construct locally flat data with equal edge marginals but no algebra-preserving finite global extension. The hard step is synchronization, not applying flat extensions independently. Success establishes a sparse representation class consistent with P8's no-uniform-order result.
\subsection{Research problem 2: fixed-data word filtration}
\textbf{Unrestricted uniform degree: refuted.} The full two-context construction above establishes that even genuine all-order scalar compressions of a positive unital map into $M_2$ and positivity of its complete word block at an arbitrarily prescribed order do not force complete positivity. The finite input algebra dimension grows and the maps do not have sharp output constraints. Meaningful residual questions concern the optimal first failing degree for a specified fixed matrix algebra, a fixed representation or a fixed mixed-data interface, and when sharp output constraints or additional multiplicative-domain hypotheses change the word criterion. Word degree is not the unrestricted matrix-level positivity index of a map. Alternative matrix-valued lifts of a scalar state are not excluded.

\subsection{Problem 3}
\textbf{Importance: high.} The unrestricted family has relaxation gap $5/24$ for a fixed objective template and arbitrarily high chosen degrees on varying graphs. Distinguish a dense hierarchy over all words in the global variables from a sparse hierarchy over clique-local words with equality of shared marginal moments. For a tree or simple-cycle cover specify each vertex set of variables, edge intersection, objective degree, rational coefficients and promised gap. Separate fixed full edge algebras from families whose edge algebras vary with the input. The running-intersection and irreducibility criteria above already treat some positive sparse cases; ask for quantitative uniformity beyond their finite extraction hypotheses. Determine whether these and interface ranks bound a finite relaxation level. Convert local flatness into an exact global state via the multiplicity criterion of Problem 1 or derive quantitative degree-controlled dual certificates. A finite-dimensional norm witness bound from the companion C*-survey is not a certificate degree bound. Negative resolution must retain sparse graph membership and a uniform objective gap as degree tends to infinity. Sun's claimed computable-size-dependent obstruction for unrestricted height-four inputs (Theorem 1.5, independent verification pending) does not establish the same claim for the specified sparse tree or cycle cover. Reuse of the high-girth family without checking sparsity is inadequate.
\subsection{Research problem 4: localized nonclosed-sum profiles}
\textbf{All-pair gap existence: classified.} For a finite OML, a strong all-pair positive-gap model exists precisely in the modular case, which is also precisely the finite-dimensional strong case. The meaningful residual concerns exact strong models of known embeddable nonmodular finite OMLs with positive gaps enforced on a prescribed proper subset of pairs. Every modular-defect pair described above necessarily has nonclosed sum; classify whether there are further unavoidable pairs, whether prescribed other sums can be made closed simultaneously, and how large a uniform rational gap can be guaranteed there while retaining the exact nonclosed joins. The fixed-source partial diagram counterexample shows that gap positivity on finitely many specified relation nodes cannot by itself imply a finite-dimensional witness; it does not contradict the all-pair classification.

\section{Conclusion}
The moment framework offers exact all-order representation criteria under boundedness, finite reconstruction under the appropriate flatness conditions, and powerful positivity certificates for free convex domains. Their model classes and semantic assumptions determine exactly what can be concluded. The finite-dimensional exact obstruction for rational tracial projection relations, the fixed-source angle-localized diagram, and the variable-source weak-OMP family exhibit different failure mechanisms; none entails the others. Specific questions about quantitative synchronization, fixed-data word-block positivity, and localized nonclosed-sum profiles remain meaningful only after the known counterexamples and established gluing criteria have been accounted for. The general Harding--Wang Problem 8 classification is not solved by this survey; known and claimed complexity results have been distinguished.

\end{document}